\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cm.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cmextra.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/symbols.map}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}

\title{Dagger Frobenius Structures and Graphical Quantum Logic: Representation, Exact Equations, and Marked-Context Classification}
\author{Joaquim Reizi Higuchi\\\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}
\date{25 December 2026 (expanded survey version 0.6.1)}
\begin{document}\sloppy\maketitle
\begin{abstract}
We survey dagger categorical models of quantum logic and the exact graphical calculi that present selected categories of quantum processes. The survey distinguishes kernel event lattices, pure Hilbert processes, mixed completely positive maps, and designated dagger Frobenius structures. One hundred and two distinct primary papers with specific theorem and proof locations consulted supply the historical and mathematical source base. We review structural representation results, finite versus infinite dimensions, interacting classical structures, scalar-sensitive completeness from stabilizer to arbitrary finite-dimensional models, rewriting theory, and computational applications. Exact finite copy-closed amalgamation and finite single-carrier trajectory compression are described separately from residual simultaneous tensor-factorization and partial context gluing problems. An explicit marked-qubit model classification exhibits the sharp orientation-bit obstruction: transition probabilities determine a unitary gauge class up to one bit, whereas a fixed real-labelled diagram equality cannot distinguish the two mirror representatives. With a fixed nonreal phase the latter obstruction can be witnessed by an exact equation. These are model-classification statements, not counterexamples to graphical completeness, and no arbitrary OML embedding theorem is claimed.
\end{abstract}
\noindent\textbf{Keywords:} dagger categories; Frobenius algebras; ZX calculus; quantum logic; phase transport.\\
\textbf{MSC 2020:} 18M05, 18M30; 81P68, 81P10.
\tableofcontents
\section{Introduction}
The aim is to organize representation, classification and equational theory together with operational interpretation. We distinguish universality, semantic completeness, derivability, algorithmic complexity and representation of a marked model. The claims regarding earlier publications refer to indicated primary theorem/proof locations consulted in 100 separate specialist articles, not to independent re-proving or reading every page of every article; additional historical and private proof resources are outside that count. We use exact Hilbert-space semantics unless explicitly declaring a projective or restricted convention. Harding--Wang \cite{HW} supplies the broader context of open orthomodular quantum-logic questions. Nothing here resolves those general questions.
\section{Definitions of dagger Frobenius and ZX syntax}
A dagger symmetric monoidal category has tensor product, composition, symmetry, and a contravariant identity-on-objects involution reversing composition. A dagger Frobenius algebra has multiplication $\mu:H\otimes H\to H$, unit $\eta:I\to H$ with tensor unit $I$, comultiplication $\delta=\mu^\dagger$, and counit $\varepsilon=\eta^\dagger$ satisfying associativity, unit, and
\[
(\mu\otimes1)(1\otimes\delta)=\delta\mu=(1\otimes\mu)(\delta\otimes1).
\]
Special means $\mu\delta=1$; commutative means compatibility with symmetry. In $\mathrm{FdHilb}$ a commutative special dagger Frobenius algebra corresponds to an orthonormal basis under $\delta e_j=e_j\otimes e_j$, $\varepsilon e_j=1$ by Coecke--Pavlovic--Vicary \cite{z2}. PVMs with higher-rank summands do not specify a unique copy map for each summand. A projection lattice records order and orthocomplement; it does not generally determine amplitudes, tensor operations, or phase gates.
In the ZX calculus, diagrams are typed morphisms on tensor powers of a qubit space. The green phase-spider from $m$ inputs to $n$ outputs is
$Z_{m,n}(\alpha)=|0^n\rangle\langle0^m|+e^{i\alpha}|1^n\rangle\langle1^m|$.
Red spiders conjugate by Hadamard tensors. Equations assert equality of linear maps (specify whether global scalars are included). Jeandel--Perdrix--Vilmart provide complete rules for Clifford+$T$, with dyadic cyclotomic matrix semantics \cite{z5}, and completeness for unrestricted pure-qubit diagrams with extended rules \cite{z6}. General ZX completeness in those languages is not an open goal. Mixed-state discard semantics also has completeness results (but not automatic for the Clifford+$T$ discard construction), notably Carette--Jeandel--Perdrix--Vilmart \cite{z18}; the result is not mixed-dimensional completeness. Mixed-dimensional pure Hilbert spaces are covered by \cite{z15} (version 2), while odd-prime stabilizer fragments are studied by \cite{z19}. Restricted phase classes and proof length are different targets.
\section{Structural scope and historical development}
Three layers of categorical quantum logic must be distinguished. The category of processes uses arrows for operations and a monoidal product for independent systems. A second layer is the poset of sharp predicates of an object, obtained from dagger kernels or orthogonal projections. A third layer equips process types with designated operations for copying, deletion, phases and controls. The last choice leads to presentations such as ZX. Completeness of a calculus for finite-dimensional matrices does not give a finite model property for arbitrary orthomodular lattices.

Abramsky--Coecke \cite{z1} furnished quantum protocols with semantics via strong compact closure and biproducts. The matrix-entry argument makes the distinction between a structural equation and one dependent on a basis transparent. Coecke--Pavlovic--Vicary \cite{z2} recognized bases as algebraic structures, and Coecke--Duncan \cite{z3} related the interaction of two structures to commutation and phase behavior. The original ZX laws captured important fragments but not all complex matrices. This survey follows their successive countermodels, completions and changes of signature. Dagger kernels \cite{z10,z13,z14} provide predicate logic without assuming a Hilbert representation. Dagger Frobenius algebras recover finite-dimensional operator algebras \cite{z26,z11}; reconstructions \cite{z23,z24,z81,z82} require additional operational or categorical conditions. The different types of completeness are usefully compared before addressing residual conjectures.

\begin{center}
\begin{tabular}{p{.25\textwidth}p{.64\textwidth}}
\toprule
Semantics & Data retained\\
\midrule
Sharp events & order, complement, intersections and joins\\
Dagger kernels & typed subobjects, orthogonality, image adjunctions\\
Pure Hilbert processes & linear maps, adjoint, tensor and complex scalars\\
CP processes & positivity, density matrices, discarding, instruments\\
Marked Frobenius structures & classical points and designated interaction laws\\
Diagram syntax & free typed expressions modulo specified relations\\
\bottomrule
\end{tabular}
\end{center}
These do not form a chain of faithful forgetful functors in every category: a pure map and its unitary phase multiple induce identical CP maps, while a set of sharp subspaces does not canonically specify its copying maps.

\section{Axioms, types and typical models}
A dagger is an identity-on-objects contravariant involution. In a dagger symmetric monoidal category, the structural isomorphisms are unitary and $(g f)^\dagger=f^\dagger g^\dagger$, $(f\otimes g)^\dagger=f^\dagger\otimes g^\dagger$. Its scalars $\mathrm{End}(I)$ form a commutative monoid by the interchange law: they need not constitute a field or even have addition. Finite dagger biproducts recover addition by $f+g=\nabla_B(f\oplus g)\Delta_A$. A map between biproducts is determined by its matrix of components $\pi_i f\iota_j$, with multiplication following from $\sum_i\iota_i\pi_i=1$. These observations explain the linear computations in \cite{z1}, with bases as further assumptions.

Compactness supplies cups and caps satisfying both snake equations. The categorical trace is obtained by closing the input and output of an endomorphism; state--map duality identifies arrows $A\to B$ with states of $A^*\otimes B$. For a finite-dimensional Hilbert space the unnormalized cup is $\sum_j\bar e_j\otimes e_j$ and has norm $\sqrt d$. The mixed-dimensional model \cite{z85} explicitly preserves dimensions. Replacing both cup and cap by normalized versions without further changes gives a snake composite $1/d$ times the identity, so scalar-sensitive equations must account for normalization.

In $\mathrm{Rel}$, the tensor is Cartesian product of sets, the dagger relational converse, and scalars Boolean. A singleton is the tensor unit but not terminal. In a matrix category over a ring with involution the dagger is the conjugate transpose, and cups exist even without Hilbert positivity. Algebraic normal forms in such a category require the stated coefficient ring; division by two cannot be introduced over arbitrary rings. In the complex Hilbert model the dagger is the adjoint. These different models motivate careful statements of theorems for a specific signature and semantic class.

\section{Subobjects, orthogonality and kernel logic}
A dagger kernel of $f:A\to B$ is a kernel $k:K\to A$ with $k^\dagger k=1$. Its subobject is ordered by factorization; complement is represented by a kernel of $k^\dagger$. Heunen--Jacobs \cite[Prop.~7]{z10} prove orthomodularity of kernel subobjects in the dagger kernel setting. In Hilbert semantics these are the closed subspaces: a closed subspace is the kernel of its complementary orthogonal projection. The elementary orthomodular law follows since if $K\subset L$, each $x\in L$ decomposes as $P_Kx+(I-P_K)x$ with both parts in $L$, the latter in $K^\perp$. This is not the modular law for arbitrary joins.

An abstract OML can occur as a kernel lattice without a Hilbert representation. Jacobs \cite[Th.~4.4 and Cor.~4.9]{z13} constructs a dagger Karoubi envelope of a Foulis semigroup: objects are selfadjoint idempotents and arrows obey source/target support equations, with annihilator projections giving kernels. The projection lattice at a distinguished object recovers the original algebra. The construction does not endow that lattice with a Hilbert-space tensor product. Pullback/left adjoint images give Sasaki hook and projection \cite[Prop.~25 and Th.~26]{z10} in the appropriate kernel setting; for an OML the exact order-adjunction uses $\pi_p(x)=p\wedge(p^\perp\vee x)$ with right adjoint $p^\perp\vee(p\wedge y)$. This does not claim that composing such operations is matrix multiplication. Directed colimits can yield complete kernel lattices under appropriate hypotheses \cite[Prop.~41]{z10}; this does not yield an embedding theorem for every abstract OML.

For a chosen copying structure, Heunen \cite[Ths.~16,18]{z14} relates disjoint copyable kernels and orthogonality. If the resulting collection is an orthocomplemented sublattice, the disjointness criterion is exactly the Boolean criterion. On finite-dimensional Hilbert space, a basis gives $2^d$ coordinate projections forming one Boolean context. In an arbitrary category, a maximal Boolean subalgebra does not automatically produce the necessary copying arrow. Complementarity of two abstract subobject collections and strong complementarity of designated Frobenius structures must also be distinguished.

\section{Products, congruences and free generation}
A one-sorted algebra has term operations on one carrier; a monoidal category has many typed hom-sets. Choose object types and generating signature $\Sigma$; take the free symmetric monoidal or dagger compact category with extra Frobenius generators if required. An equational presentation is a congruence on parallel arrows stable under tensor, composition and dagger. One cannot identify arrows of different source or target without a specified isomorphism. Quotienting by nonzero scalar proportionality cannot recover normalization or distinguish every nonzero scalar; the zero case remains special.

For a model functor $J:F_\Sigma\to\mathcal M$, soundness means the generated presentation congruence is contained in the kernel of $J$, and completeness means it equals that kernel. Expressivity asks about the image of $J$, a separate property. A coordinate formula representing every matrix proves expressivity but not completeness until every syntactic diagram is reduced by its own rules. This distinction is crucial for comparisons among ZX, ZW, and ZH.

Abramsky--Duncan \cite[Th.~22]{z27} prove full completeness of a proof-net presentation of the free strongly compact closed category with biproducts on an involutive base. Distributing tensor over sums, an arrow becomes a matrix of labelled matchings and closed loops. This is a structural theorem about the free category. In a chosen ZX presentation the distinguished generators have further equations; keeping only structural proof-net equality does not recover them.

Bonchi et al. \cite[Ths.~3.3,4.6,5.6]{z69} represent free Frobenius diagrams by hypergraph cospans. Discrete boundary maps type the free input/output ports, hyperedges represent nonstructural generators and vertices absorb the Frobenius connectivity. Composition is pushout of cospans. Their coproduct universal property identifies algebraic and combinatorial descriptions. Without Frobenius equations, monogamous acyclic cospans and convex matching replace unrestricted graph matching; the converse proof uses decomposition into preceding/middle/following subdiagrams. The multisorted construction \cite{z33} handles differing wire types explicitly. This foundational comparison justifies rule matching, but does not imply automatic global soundness of unrestricted hypergraph transformations or any bound on proof lengths.

Dagger idempotent splitting is another kind of completion. Given a projection $p=p^\dagger=p^2$, its formal splitting object $(A,p)$ has identity $p$ and maps $f:(A,p)\to(B,q)$ satisfying $qfp=f$. In Hilbert semantics it is the range of $p$ with the inherited inner product. CP idempotents require their own splitting theorem because their ranges are not necessarily multiplicatively closed subalgebras with the inherited product. This illustrates the difference between quotients of syntax and categorical enlargement.

\section{Classification of classical and Frobenius structures}
Coecke--Pavlovic--Vicary \cite[Th.~5.1 and Cor.~7.2]{z2} prove their structure theorem by representing right multiplication operators and using spectral decomposition. The Frobenius law links adjoints to multiplication, enforcing orthogonality of a basis, and specialness normalizes the basis. The result identifies classical copying structures rather than arbitrary Hilbert operators. An arbitrary isometry is not a copy-preserving map.

\begin{proposition}
Let $e_1,\ldots,e_d$ and $u_1,\ldots,u_b$ be copy bases. A linear map intertwining both copy and delete takes every $e_i$ to one $u_j$ with coefficient exactly one. If the map is isometric, the label map is injective; if unitary, it is bijective.
\end{proposition}
\begin{proof}
Write $fe_i=\sum_j a_{ij}u_j$. The copying condition forces $a_{ij}^2=a_{ij}$ and $a_{ij}a_{ik}=0$ for $j\ne k$. Deletion makes the sum of coefficients one. Exactly one coefficient is one. Isometry then preserves distinct orthogonal vectors.
\end{proof}
A rank-one projection therefore forgets a phase which the copy action records. A PVM of higher-rank summands does not determine the copy maps inside its summands.

Noncommutative dagger Frobenius structures recover finite-dimensional C*-algebras under the proper involution and inner-product conditions \cite[Ths.~4.7,5.2]{z26}. On $M_d$ with Hilbert--Schmidt orthonormal matrix units, the multiplication satisfies $\mu(E_{ij}\otimes E_{kl})=\delta_{jk}E_{il}$, hence
\[
 \mu^\dagger(E_{il})=\sum_j E_{ij}\otimes E_{jl},\qquad
 \mu\mu^\dagger(E_{il})=dE_{il}.
\]
For $d>1$ this natural structure is not special. Rescale the multiplication by $d^{-1/2}$ and unit by $d^{1/2}$; direct sums require compatible normalization on each summand. CP* uses normalizable dagger Frobenius objects, not arbitrary associative algebras.

The same graphical axioms can have qualitatively different models. Heunen--Contreras--Cattaneo \cite[Ths.~7,16]{z31} recover groupoids in sets and relations. Specialness makes the relational multiplication partially single-valued; units determine source and target; Frobenius gives inverses. The functorial theorem also distinguishes types of relational and functional morphisms. The regular-logic interpretation extends to relational models over regular categories \cite[Th.~3.4]{z34}; additional Mal'cev conditions imply structural constraints on CP relations and broadcasting. In the finite Hilbert setting \cite[Ths.~24,26,30]{z57} classifies a specific two-dimensional interacting $Z^*$-algebra signature using quadratic algebra relations. This is not classification of all Frobenius pairs up to physical unitary.

Frobenius monads supply an alternative category-theoretic formulation. Heunen--Karvonen \cite[Th.~4.9]{z28} identify appropriate strong dagger Frobenius monads with Frobenius monoid objects; evaluation on the tensor unit recovers the monoid, and the strength produces the natural comparison with tensoring. The unitary-strength hypothesis is needed. Such a construction is not an equivalence between arbitrary endofunctors and object-level algebras.

\section{Interaction laws, phase groups and constraints}
In a specified orthonormal basis, diagonal unitaries act by phase on each coordinate. Combining spiders in the same color multiplies the phase coefficients (adds angles in the usual qubit convention). Strong complementarity is stronger than mutual unbiasedness. Under coherence and invertible scalar normalizations, Coecke--Duncan \cite[Ths.~9.15,9.24]{z3} establish relationships among closure of classical points, commutation with the comultiplication, and scaled bialgebra equations. The finite-dimensional classification \cite[Cor.~3.10 and Th.~3.11]{z4} realizes the pair through a finite abelian group and its character basis. The same paper's Theorem 4.2 bounds a pairwise strongly complementary family in dimension $d>1$ by two. This is not a limitation to two mutually unbiased bases.

For a finite abelian group $G$, the character state $|G|^{-1/2}\sum_{g\in G}\chi(g)|g\rangle$ has squared overlap $1/|G|$ with each group-element basis vector. The scaled group multiplication $|g\rangle\otimes|h\rangle\mapsto |G|^{-1/2}|gh\rangle$ relates the two copying structures. Thus group data and classical points cannot vary independently while preserving the specified bialgebra laws. The more general algebraic analysis in \cite{z54} clarifies the role of quasi-specialness and the basis of classical points in group structure. We distinguish this from arbitrary pairs of marked PVMs and make no computational speedup claim based on these algebraic identities.

In Mermin scenarios, nonlocality can depend on an algebraic extension of a subgroup of classical phases \cite[Ths.~4.7,4.8]{z86}. A system of integer equations with right-hand sides in the subgroup may be solvable in the phase group but not within the subgroup; with the paper's designated strong complementary pair and classical-point basis this produces a contextual obstruction. In the trivial-extension case classical solutions replace the phases and yield a local hidden-variable model for the stated scenarios. For example $2x=2$ has a solution in $\mathbb Z_4$ but not in the subgroup $2\mathbb Z_4$; a projection to a direct summand of a group instead sends every extension solution to a subgroup solution. The graph and group distinctions matter here, not merely the cardinality of possible phases. The theorem applies to specified Mermin arguments, not every Bell scenario.

\section{Representation and the infinite-dimensional boundary}
Heunen--Kornell \cite[Ths.~8,10]{z23} characterize real or complex Hilbert categories with a package including a separating simple unit, dagger biproducts, dagger equalizers, appropriate kernels and directed colimits. The reconstruction uses scalar and orthomodular geometry and the functor $\mathrm{Hom}(I,\cdot)$; extension over orthonormal bases yields the equivalence. The contraction category has its own characterization \cite[Th.~26]{z24} through dagger rig and norm-related structural axioms. Both are theorems about categories with extra axioms, not finite equational axiomatizations of lattices.

The failure of ordinary infinite-dimensional compactness is direct. A normal Hilbert tensor state implementing the identity via the usual map--state duality would be Hilbert--Schmidt, hence its induced operator compact, which the identity on an infinite-dimensional Hilbert space is not. In an infinite copy basis, deletion $\varepsilon(e_i)=1$ is not bounded: $N^{-1/2}\sum_{i=1}^N e_i$ has norm one but image $\sqrt N$. Consequently an infinite-dimensional version of the diagram calculus must alter its semantic structure; simply keeping the finite-dimensional axioms does not suffice.

Abramsky--Heunen \cite[Ths.~20--22]{z97} show for their commutative special nonunital Frobenius class in Hilb that the basis form, semisimplicity, the $H$ axiom and directed isometric colimits of finite unital structures are equivalent. In separable dimension, suitable approximate units are equivalent as well. This uses the Ambrose structure theorem and continuity of adjoint-related maps. The question whether the Frobenius property alone implies $H$ in that setting was subsequently settled by Poinsot \cite[Th.~3.2(4), revised author version]{z101}: commutative special nonunital Hilbertian Frobenius semigroups (bounded multiplication with its Hilbert adjoint and $\mu\mu^\dagger=1$) correspond to orthonormal bases, without assuming $H$. The structural decomposition into the orthogonal complement of the radical and the radical identifies the former with the closed span of pairwise orthogonal group-like vectors; the radical equals the annihilator. Specialness makes multiplication surjective, so the annihilator vanishes and the group-like vectors have norm one. This is not a theorem for arbitrary noncommutative Frobenius semigroups, nor a bounded deletion map on an infinite orthonormal basis. Gogioso--Genovese \cite[Ths.~4.3,4.4,4.11]{z66} obtain compactness in a nonstandard category with hyperfinite truncations and designated bases, recovering periodic position/momentum structures by a hyperfinite Fourier construction. The strict equalities inside that category do not contradict noncompactness of the ordinary Hilbert category.

Operational reconstruction provides another perspective. Selby--Scandolo--Coecke \cite[Lem.~4.9]{z81} derive symmetric state cones under finite-dimensional process postulates and invoke Koecher--Vinberg to obtain Euclidean Jordan algebras; further hypotheses are needed to select complex quantum theory. Tull \cite[Ths.~7.9,8.1]{z82} obtains a generalized finite quantum theory over a phased ring via dagger kernels, purification and coarse-graining, with boundedness ensuring equivalence and further probabilistic assumptions selecting real or complex models. These reconstruction routes explain the strength of the extra assumptions rather than collapsing the general categorical semantics to Hilbert geometry by definition.
\section{Universal equations and the meaning of completeness}
A structural completeness theorem precedes the more familiar concrete ZX theorems. Selinger \cite[Th.~2.2]{z22} proves that an equation in the language of dagger compact closed categories follows from the axioms exactly when it holds in all finite-dimensional Hilbert spaces. The separation proof is constructive: label the edges of a chosen simple diagram by independent basis indices and entries of each generator by variables, then compare coefficients of the corresponding scalar polynomial. The chosen labelling makes the diagram's connectivity visible in a monomial; the handling of dual wires and loops is essential. This also permits a separating interpretation over suitable algebraic scalar entries. This is universal validity across dimensions and interpretations, not an assertion that dimension two detects every structural equation. Nor does it constrain specified generators to be unitaries, copy maps or projections. Such constraints are not part of the free dagger compact signature.

For a specific graphical calculus choose a finite or parameterized generating family and the interpretation $J$. Distinguish three questions:
\begin{enumerate}
\item Does every map of the target fragment have a diagram?
\item If $J(D)=J(E)$, is there a derivation using the currently specified equations?
\item Is equality decidable or efficiently decidable under a finite encoding, and can one construct short derivations?
\end{enumerate}
A completeness theorem need not supply a practically efficient normal form. A global equation between complex matrices may even have arbitrary real labels with no chosen effective presentation. Therefore algorithmic conclusions require an input language and a size measure independent of the mathematical completeness claim.

\subsection{Early exact and projective stabilizer theories}
Backens \cite[Ths.~19--21]{z7} obtains completeness for stabilizer ZX in the appropriate projective setting. The proof makes all open diagrams into states by cups, reduces to graph states with local Clifford operations, and compares pairs of graph-state forms through local complementation. The normal form comparison uses a finite classification of single-qubit Clifford decorations and a graph transformation; it is not the scalar comparison of all complex matrices. The follow-up \cite[Ths.~14,16]{z8} restores exact scalars using inverse scalar diagrams and zero rules. Zero needs special treatment because projective semantics can quotient every nonzero scalar while retaining a distinct zero map. Backens--Perdrix--Wang \cite[Ths.~3.3,3.8]{z9} remove redundant generators and study rule independence for a simplified presentation.

The first single-qubit Clifford+$T$ normal form \cite[Ths.~5,6,8]{z92} uses an inductive reduction of products by single-qubit phase increments and Hadamard gates. A nontrivial reduced form cannot have interpretation proportional to the identity, so the relative unitary of two distinct normal forms yields a contradiction. This settles the specified projective one-wire group, not arbitrary multiqubit or nonunitary diagrams. Ranchin--Coecke \cite[Section IV]{z78} translate the stabilizer equations into a chosen circuit language, including the requisite circuit representatives of interacting gates. A circuit-only derivation theorem does not in general follow automatically from a diagram theorem, because intermediate expressions need not be circuits of the same boundary convention. Duncan--Perdrix \cite[Ths.~3.3,4.7]{z41} give a pivoting approach for real stabilizer quantum mechanics with a restricted Euler requirement; the presence or absence of a complex phase label changes the fragment.

\subsection{Countermodels and completion of general pure ZX}
A historical strategy to refute derivability interprets each angle $\alpha$ as $k\alpha$ while leaving other generators in their standard interpretation. For suitable integers $k$, additivity and the fixed-angle rules of an earlier presentation remain sound but a nonlinear Euler relation fails. Schröder de Witt--Zamdzhiev \cite[Section 2]{z88} give such an incompleteness result. Cyclotomic supplementarity \cite[Ths.~7,10]{z39} then isolates independent prime-indexed rules in a specified earlier system. Combining equations for primes can derive certain composite cases, yet all such additions need not yield general completeness. These are rigorous independence and incompleteness statements relative to hypotheses, not permanent limits on graphical reasoning.

The subsequent Clifford+$T$ theorem of Jeandel--Perdrix--Vilmart \cite[Th.~1]{z5} uses the integer/dyadic coefficient description with a primitive eighth root of unity. Schematically, the coefficient ring is
\[
 R=\mathbb Z[1/\sqrt2,i]=\mathbb Z[1/2,\omega],\qquad \omega=e^{i\pi/4}.
\]
Multiplication by $\omega$ on a suitable finite module over $\mathbb Z[1/2]$ is represented by a matrix, permitting conversion of cyclotomic coefficients to dyadic matrices with auxiliary wires. A complete ZW presentation for the target coefficients provides the intermediate derivation. The inverse translation is shown to respect equations and restore the input diagrams; these two proof obligations, not simply the existence of a translation, establish completeness. Beyond Clifford+$T$, \cite[Th.~6]{z6} needs an additional nonlinear phase equation appropriate for arbitrary complex amplitudes, together with its corresponding proof transfer. The change of signature is mathematically substantive.

To isolate the role of translation, suppose calculi $\mathcal A,\mathcal B$ interpret in the same semantic category. Let $F$ translate $\mathcal A$ terms to $\mathcal B$, and $G$ translate back. Assume $J_{\mathcal B}F=J_{\mathcal A}$, $G$ sends all generating equations of $\mathcal B$ to derivable equations of $\mathcal A$, $GF(D)=D$ derivably for each generator and consequently every term, and $\mathcal B$ is complete for the image. Then
\[
 J_{\mathcal A}D=J_{\mathcal A}E
 \ \Longrightarrow\ F(D)=F(E)\text{ in }\mathcal B
 \ \Longrightarrow\ GF(D)=GF(E)\text{ in }\mathcal A
 \ \Longrightarrow\ D=E.
\]
Without the middle derivability condition, a semantic inverse translation cannot establish completeness. There is a second, more general, typed version of this argument. For each parallel pair $D,E:A\to B$, suppose $F(D),F(E):A'\to B'$ are parallel encodings with equal semantics whenever $J_{\mathcal A}(D)=J_{\mathcal A}(E)$. Assume completeness for the encoded fragment, a back-translation carrying derivations to derivations, and a fixed well-typed recovery context $R_{A,B}[-]$ whose application to the back-translated encodings is derivably $D$, respectively $E$. Encoded equality then gives equality after applying the context, so $D=E$. The same-type version above is the special case with trivial recovery context. In the Clifford+$T$ translation of \cite[Prop.~5--7 and Cor.~1]{z5}, the forward encoding adds two auxiliary wires, with equality-reflection given by Proposition 5; the back-translation preserves the specified rules and plugging the recovery maps restores the original diagram. Thus this example belongs to the second form, not a literal same-typed inverse functor. Related proof-transfer architectures occur in \cite{z6,z53,z63,z42,z76,z15} under their respective coefficient and typing restrictions.

Ng--Wang \cite[Prop.~5.1 and Th.~5.2]{z53} use additional triangle and scalar-box generators for exact pure qubit maps and obtain a separate Clifford+$T$ presentation \cite[Th.~6.2]{z63} by restricting the coefficient ring. Vilmart \cite[Ths.~2,17]{z42} obtains a complete triangle-augmented $\pi$ fragment for Toffoli--Hadamard matrix semantics and extends to certain linear or Clifford+$T$ phases. His later near-optimal pure-qubit axiomatisation \cite[Th.~1]{z16} derives previous nonlinear rules from a smaller presentation using a general Euler decomposition. Rule-count comparisons require accounting for generator arity, parameterized axioms, side conditions and structural meta-rules. A smaller rule list may contain more complicated equations.

An internally normalized algebraic approach is developed by Wang \cite[Th.~3.3]{z61} and separately \cite[Th.~5.1]{z62}. In the second, a vector is realized via elementary matrix operations, the generators reduce to fixed coefficient forms, and contractions of two output wires preserve normality. State--map duality extends the theorem to all typed maps. The first algebraic presentation employs a green box with general coefficients and derives translated ZH rules rather than merely using trigonometric completeness. These proofs make the role of algebraic coefficients explicit and distinguish an exact matrix identity from the parameters of a particular circuit gate alphabet.

\section{Normal forms, arithmetic and higher dimensions}
The ZW calculus uses distinct black and white structures related to entanglement and supplies integer matrix normal forms \cite[Ths.~13,15]{z21}. The ZH calculus replaces the second copying structure with a controlled coefficient H-box: with a fixed arity its tensor has a distinguished all-ones entry and a chosen amplitude on that entry. This encodes Boolean nonlinear operations and supports a coefficient-indexed normal form \cite[Ths.~3.1,3.15]{z20}. The normal form multiplies contributions affecting individual entries, and its closure under composition is proved separately. The phase-free ZH calculus \cite[Th.~4.6]{z76} is complete for its specified fragment via triangle ZX. Backens et al. \cite[Ths.~4.4,7.10]{z49} prove dyadic/ring-valued ZH completeness, under the explicit ring hypotheses; their localization discussion assumes two is not a zero-divisor. We do not infer the localization theorem for rings containing 2-torsion. These coefficient restrictions distinguish exact arithmetic results from the complex universal presentations.

One can compare the mechanisms through an elementary identity. For $V=\C^d$ with computational basis, $|j\rangle\langle k|$ is a composite of a labeled effect and a labeled state. Each linear map $M:V\to V$ is a sum $\sum_{j,k} M_{jk}|j\rangle\langle k|$. Any graphical calculus representing these matrix units, scalar multiplication and exact addition of parallel diagrams represents $M$. To prove a normal form, however, the calculus must also derive the necessary collapse of any diagram to that sum, including contractions along every wire and removal of zero coefficients. The same mechanism generalizes to mixed wire dimensions. It is an explicit example of why a numeric semantic equality is not a syntactic proof.

The early qudit universality theorem \cite[Th.~2]{z64} represents operations using the phase structure of complementary Fourier observables and controlled transformations; it does not give a complete equation set. A mixed-dimensional representation theorem by Wang \cite[Th.~5.3]{z67} realizes an arbitrary rectangular matrix by a coordinate vector on dimension $st$, followed by a splitter carrying quotient/remainder indices and contraction of a $t$-wire. This realizes each matrix uniquely in the designated representation but leaves derivability from all diagrams separate.

For qutrits, Wang \cite[Ths.~5.5,5.6]{z17} uses weighted graph-state reductions over $\mathbb F_3$ in projective stabilizer semantics. Booth--Carette \cite[Ths.~3,26,28,29]{z19} develop exact odd-prime stabilizer ZX, including Gauss-sum scalar forms and zero handling, and also the corresponding mixed-state theory. Poór et al. \cite[Th.~18]{z87} provide a further odd-prime affine-plus-phases normal form. Affine constraints reduce to reduced row echelon form and the quadratic phase reduces to a polynomial on free variables. That argument gives a characteristic-$p$ version of canonical comparison, not a universal continuous-phase normal form. Their Clifford layered decomposition \cite[Th.~21]{z87} relies on invertible matrices over the prime field and Gaussian elimination.

Poór et al. \cite[Th.~1]{z65} prove completeness of the ZXW syntax for arbitrary finite dimensions: bent Z, W and Fourier generators reduce to canonical forms; tensor products and partial traces of normal forms reduce again. The follow-up ZX-only result of Poór--Shaikh--Wang \cite[Th.~1]{z15} uses mixed-dimensional Z-spiders with general complex coefficients and qudit X-spiders, via mutual translations to finite-dimensional ZW. This is a general pure finite-dimensional theory, not merely prime-dimensional stabilizer mechanics. It is also not completeness of a phase-only language with a fixed finite gate alphabet. Thus an alleged open problem of general finite-dimensional ZX completeness requires substantial respecification to be meaningful.

A genuinely different symmetry is present in fermionic processes. De Felice--Hadzihasanovic--Ng \cite[Th.~4.10]{z83} construct a monoidal equivalence between a fermionic ZW presentation and finite local fermionic modes with parity-homogeneous maps. The swap representing fermionic exchange differs from the structural permutation; the proof explicitly reduces bent generators and normal-form plugging, including the effect of signs. The extension to coefficient rings requires a half-unit in the indicated argument. This is not a statement about arbitrary bosonic or anyonic systems or general noisy fermionic processes.

\section{Finite presentation, independence and effective proof search}
The number and minimality of rules require a precise convention. Backens--Perdrix--Wang \cite[Lems.~3.2--3.8 and Th.~4.6]{z55} analyze a simplified nine-rule stabilizer presentation with a chosen connectivity meta-rule, exhibiting countermodels and graph-connectivity or parity invariants. Two remaining independence questions were noted in that publication. Stoltz \cite[Th.~3.1, Th.~5.6 and Cor.~5.7]{z56}, a 2026 preprint, claims solutions within that presentation: one countermodel rescales the spider interpretation, the other uses module matrices over dual numbers in characteristic five to separate an omitted rule. These are reported as claims with their proof loci consulted; no assertion is made that every matrix entry in the new proof has been independently rechecked. The precise result, even if completely verified, would not establish the smallest axiom count across all possible signatures. We keep semantic completeness and syntactic independence separate.

The direct finite-algebraic evaluation problem can be solved independently of rewrite completeness. Fix finite labeled generators with algebraic matrix entries, and fixed syntactic dimensions. Computing each matrix product, tensor and sum in a computable number field gives exact equality testing. For finitely many generators and a finite effectively enumerable sound complete rewrite calculus, at each fixed size there are finitely many well-typed diagram encodings modulo canonical naming of vertices. For every pair whose matrices agree, enumerate derivations until all finitely many pairs have witnesses; the maximum discovered length bounds the maximal minimal length on this finite input class. This observation gives a computable bound, not a complexity estimate. For arbitrary computable real labels there is no uniform exact equality test even for pairs of scalar expressions without extra encoding hypotheses. The constructive search claim is limited to effective presentations.

Parameterized angles can sometimes be treated exactly without replacing them by arbitrary real constants. Jeandel--Perdrix--Vilmart \cite[Ths.~3--6]{z6} use linear phase diagrams with coefficient multiplicity bounds; a matrix entry is a finite Laurent polynomial in the exponentials of the shared angles. For example, if
\[
 f(z)=\sum_{\ell=-r}^s c_\ell z^\ell,\qquad z=e^{i\alpha},
\]
then $z^r f(z)$ is a polynomial of degree at most $r+s$. Agreement of two such expressions at $r+s+1$ distinct nonzero values detects equality identically, by the elementary root bound. For several independent angles, the Cartesian product of appropriate finite test sets and induction on variables suffices; multiplicity counts link this idea to diagrammatic proofs. This argument does not apply to nonlinear angle functions of arbitrary form. The rational-angle normal form \cite[Ths.~4,5 and Cor.~2,3]{z44} identifies further fragments with cyclotomic/cancellation behavior, with assumptions on allowed coefficient groups and basic phases. Random continuous parameter evaluation \cite[Section~4]{z45} may detect analytic inequality almost surely when the analytic expression is nonzero; ideal sampling results are not finite exact floating-point guarantees.

Confluence is a different problem from equality. Orienting equations into a rewrite system may give terminating reductions with distinct normal forms for equivalent diagrams, or it may produce infinite reduction sequences. Bonchi et al. \cite[Cor.~4.1 and Th.~5.3]{z70} give confluence-decision mechanisms for computable terminating systems on suitable free PROPs with Frobenius structure by examining finitely many pre-critical pairs of graphs with interfaces. The proof requires that the possible overlaps and their joinability can be computed; without interfaces, the corresponding ground confluence question can be undecidable. Convex matching without Frobenius requires extra conditions, including left-connectedness or path joinability in their extensions. Thus the result does not automatically prove that a complete ZX calculus has a complete terminating orientation.

A concrete demonstration of this gap is Peham--Burgholzer--Wille \cite[Th.~2]{z74}: equivalent circuits with ancillary wires can simplify under a specified reduced-gadget strategy to a diagram other than identity. As the same semantics has complete presentations, this is a strategy counterexample, not an incompleteness theorem for all ZX. Formal verification tools, such as the Quantomatic procedure in \cite{z37}, rely on choices of cost-decreasing rules and graph matches. A proof about how that strategy behaves must specify the rewrite subset and the permitted ancillary initialization or disposal; mere universal completeness gives no algorithmic efficiency guarantee.

\section{Typed circuit equality and classical computational fragments}
Circuit primitives can be a strict subset of a graphical presentation. Clément et al. \cite[Th.~38]{z40} construct a complete equational theory for their exact unitary circuit language through a linear-optical encoding using $2^n$ modes and Gray-code-style decoding. That encoding preserves the specified semantic comparison but does not preserve the tensor presentation as a simple small-size operation. It allows transfer of linear-optical equations after proving recovery; it does not prove completeness for arbitrary CP maps or postselected diagrams. This is a useful counterpart of Selinger's free categorical theorem and of the normal-form transfer argument.

A different computational fragment is the ZX\& calculus \cite[Th.~4.7]{z72}. In it specified copy/AND structures present spans of finite sets with powers-of-two object cardinalities, via a pushout of typed presentations based on reversible Toffoli circuits and ancilla maps. Reciprocal functors on generators establish the monoidal equivalence. This is not ordinary complex Hilbert semantics. Munson--Coecke--Wang \cite[Ths.~5.1,6.1]{z91} derive AND-based phase-gadget identities and prove completeness of a selected Boolean circuit family by deriving the known reversible circuit rules, using a restricted ZX presentation. The first proof obligation is to recover the reversible equations, not to hope that they follow efficiently from a general completeness theorem.

The sum-over-paths presentation gives yet another exact language for arithmetic quantum circuits. Vilmart \cite[Ths.~5.3,6.9]{z52} proves equality completeness for dyadic fragments through translations to ZH. The proposed oriented system is terminating but not confluent; it illustrates why a finite semantic normal form and a practical confluent rewrite strategy are not the same. Its phase constraints and ancilla gadgets are necessary for the transfer. SZX \cite[Ths.~3.2,3.5,4.11]{z51} addresses a different problem, scale: introduce thick typed wires, dividers and gatherers, then translate back to thin-wire diagrams with coherence. For a particular finite register size the expanded representation is complete, but induction over arbitrarily sized families is not automatically expressible. The distinction between fixed finite registers and quantified families will reappear in the proof-complexity questions.
\section{States, purity and mixed processes}
A state in a process category is an arrow $I\to A$. A pure Hilbert state $|\psi\rangle$ has norm one when $\psi^\dagger\psi=1$. This describes a vector with phase, not necessarily a physical ray. In the CPM construction a pure map $f:A\to B$ gives the CP map $\rho\mapsto f\rho f^\dagger$. A phase multiple of $f$ induces the same CP map; conversely for nonzero maps equality of their single-Kraus CP transformations implies equality up to unitary phase by the rank-one Choi representation. Thus pure-to-mixed semantics loses global phase but retains probability magnitudes, unlike a general quotient by nonzero scalar proportionality.

Selinger's CPM construction for dagger compact categories, and the normalizable CP* construction of Coecke--Heunen--Kissinger \cite[Th.~3.3 and Props.~3.4,3.5]{z11}, separate pure morphisms from physically mixed transformations. In finite Hilbert space the CP* objects are finite-dimensional C*-algebras, with CP maps as arrows; the CPM objects correspond to full matrix algebras. The direct sums of the finite-dimensional C*-algebra classification are natural hybrid classical-quantum objects. The category of all CP maps is not restricted to trace-preserving channels: normalization is an extra condition on the distinguished discard operation. Consequently a closed scalar in a pure category can be an amplitude in $\C$, while in a CP category of positive maps the closed scalar is nonnegative real.

There is also a classification of the distinguished classical structures inside mixed-state semantics itself. Heunen--Boixo \cite[Ths.~3,6,10]{z29} identify canonical classical structures in the relational CPM category, reduce the finite Hilbert case to a Choi positivity condition, and provide criteria for canonical structures. Their partial classification is not the present endpoint. Gogioso \cite[Ths.~4--5, Lem.~6, Cor.~7]{z102} proves that every special symmetric dagger Frobenius algebra in $\mathrm{CPM}(\mathrm{FdHilb})$ is canonical, induced by a pure one. The purification of a CP isometry is decomposed into weighted mutually orthogonal pure isometries. Applying both the unit/counit law and the snake equations to an isometric comonoid forces the relevant trace coefficients to vanish off the diagonal, excluding a genuinely mixed sum; scalar phases are removed by normalizing the counit, yielding the Frobenius identities in the pure category. In particular the classical (commutative special dagger Frobenius) case is solved. This conclusion requires the complete Frobenius hypotheses; it does not classify arbitrary CP comonoids or arbitrary CP isometries as pure.

The infinite-dimensional CP analogue is a useful comparison. Coecke--Heunen \cite[Cor.~12 and Th.~13]{z12} prove a contravariant symmetric monoidal isomorphism between CP-infinity of Hilbert spaces and normal CP maps between type-I von Neumann algebras. The proof uses Stinespring plus the structure of normal representations of $B(H)$:
\[
 \phi:B(K)\to B(H),\qquad \phi(X)=V^\dagger(X\otimes I)V,\qquad
 V:H\to K\otimes E.
\]
The equivalence of differing dilation maps is phrased by equality of tests on positive operators, which span the algebra. It holds without a finite-dimensional compact cup, and normality is required. If $\phi(I)=I$, then $V$ is an isometry, which is the channel condition in the Heisenberg convention. This statement does not characterize arbitrary (possibly nonnormal) CP maps or arbitrary von Neumann algebras by one Hilbert tensor diagram.

Discard in a graphical presentation poses an independent completeness problem. For two finite pure maps with environment outputs $A\to B\otimes E$ and $A\to B\otimes F$, CP equality means equality after discarding the environment in the induced CP map. Pure completeness alone does not show that the necessary environment equivalences can be expressed using the available pure isometries. Carette et al. \cite[Th.~1 and Cor.~1]{z18} establish a transfer criterion based on enough isometries and lifting, and obtain mixed-state completeness in specified pure languages; the same discard construction does not automatically work for Clifford+$T$, where a counterexample to enough isometries is given. Booth--Carette \cite{z19} prove an odd-prime stabilizer mixed-state version. These results must not be confused with the arbitrary mixed-dimensional \emph{pure} theorem \cite{z15}. An exact mixed-dimensional language requires checking its own environment and scalar assumptions.

Idempotent splitting provides an alternative route from pure quantum objects to classical-quantum systems. Coecke--Selby--Tull \cite[Th.~2.13 and Cor.~3.4]{z73} compare biproduct completion with splitting of causal idempotents. In finite matrix quantum theory, a trace-preserving CP idempotent has a range description in blocks $M_{a_k}\otimes\tau_k$ with fixed density operators on auxiliary spaces; splitting through the direct sum of $M_{a_k}$ produces the category of finite-dimensional C*-algebras and CP maps. This verifies the causal splitting statement rather than asserting that every CP idempotent is an orthogonal projection in the Hilbert--Schmidt space or that the range has its original inherited product. General relational/modal categories may lack the equivalence. Heunen--Vicary--Wester \cite[Ths.~15,16]{z30} take higher-category analogues in a classical-object subcategory where 1-morphisms are matrices of finite C*-algebras and 2-morphisms matrices of CP maps. Horizontal composition uses sums of tensor products. This is a typed higher-categorical extension, not a classification of all possible 2-categorical quantum objects.

\section{Probability and observable data}
For pure Hilbert vectors, transition probability is $|\langle\phi,\psi\rangle|^2$, not the complex inner product itself. In the mixed setting an effect $0\le E\le I$ evaluated in a density matrix $\rho$ is $\operatorname{Tr}(\rho E)$. The probability assigned to a complete PVM $\{P_j\}$ sums to one. A scalar equality of arbitrary process arrows need not be a probability equality: global phase and interference become visible in compositions with specified context, and probabilities require the appropriate normalized inputs and effects.

The classical-model version of categorical probability uses positive scalars, normalized states and discard. Coecke--Spekkens \cite[Props.~3.8--3.10]{z96} describe Bayesian inference diagrammatically via Frobenius multiplication and suitable modifiers. The classical compatibility conditions allow modifiers to move across spiders, ensuring the relevant state products commute. For ordinary finite probability distributions $p_{ij}$ and strictly positive marginals $p_i,q_j$, one has $p(i|j)=p_{ij}/q_j$ and $p(j|i)=p_{ij}/p_i$, so multiplying or dividing by the appropriate marginal is the elementary form of the inversion. In the noncommutative setting inverse and ordering conventions must be specified; noninvertible marginals require support restrictions. A graphical similarity to the classical rule is not a proof of equality of noncommutative conditional probabilities.

Categorical quantum-design models \cite[Ths.~5.8--5.10]{z68} encode families of projections by CP maps from labeled classical states. For a family of mutually unbiased bases $(e_{a,i})$ in dimension $d$, the Gram matrix of rank-one projections under $\operatorname{Tr}(PQ)$ consists of diagonal blocks $\delta_{ij}$ and off-block entries $1/d$. This matrix is fixed by the MUB condition but does not specify all complex triple amplitudes, or full generated operator algebra data. Their categorical constructions use the tensor product of designs, for which uniformity and regularity survive but balance need not. The argument is a useful model for separating scalar overlap from structural classification.

The precise remaining ambiguity for three qubit contexts is treated below. A simple preliminary comparison is that all genuinely distinct pairs of complete two-outcome rank-one contexts on a qubit have the same abstract marked horizontal sum lattice. Their overlap probability can vary continuously as one rotates one axis against the other. Therefore the lattice cannot recover even the measurement transition table. More subtly, a complete table can leave a nontrivial orientation class whose complex amplitude cannot be inferred from it. This is a structural distinction in the particular model, not a challenge to the completeness of a scalar-sensitive diagram language with all phase data specified.

\section{Measurement, copying and information disturbance}
For an orthonormal basis $(e_i)$, the copy map sends $e_i$ to $e_i\otimes e_i$, whereas its linear action on a superposition $\psi=\sum_i c_i e_i$ is $\sum_i c_i e_i\otimes e_i$. This is generally not $\psi\otimes\psi$. The coordinate-copy proposition already proves the restriction on which normalized vectors are exactly copied. In abstract categorical terms, Abramsky \cite[Th.~11]{z25} shows that a coherent natural cloning operation on compact categories gives collapse: every endomorphism is a scalar multiple of identity in the stipulated setting. Naturality across all morphisms is much stronger than a selected classical comultiplication. Thus the abstract no-cloning argument and the concrete distinction are consistent.

A measurement with outcomes $(P_i)$ has an instrument that records outcomes and performs $P_i\rho P_i$ (for a projective Lüders measurement). Forgetting the classical outcome yields $\rho\mapsto\sum_i P_i\rho P_i$, a CP trace-preserving map. For higher-rank outcomes this does not determine a fine-grained copying basis. In the Heisenberg picture the same instrument yields conditional effect pullbacks. If $f$ is an isometry, discarding its output equals discarding its input, but a postselection effect need not preserve normalization. Each measurement branch is thus different from an unconditional gate; an equality that holds only after normalization of each nonzero branch must specify that convention.

Heunen--Boixo \cite[Ths.~3,6]{z29} compare classical structures in CPM. In the matrix model the associated Hilbert-space copy map on the Hilbert--Schmidt space must also be completely positive; the Choi test is additional and nontrivial. A Hilbert--Schmidt orthonormal basis alone is not sufficient, as the example of Pauli basis illustrates. Their classification questions should not be confused with the already established orthonormal-basis classification of pure special commutative Frobenius structures. For the relational case, closure of compatible relations differs from the Hilbert positivity requirement; one must not propose universal broadcasting or cloning counterexamples from an untyped comparison.

\section{Composition, interfaces and tensor locality}
Composition of physical systems uses the tensor product, not a lattice direct sum. Tensoring is bilinear in finite matrix semantics: $(f+g)\otimes h=f\otimes h+g\otimes h$. The tensor product of two SCFA structures can be defined on $A\otimes B$ by taking the products of their basis vectors in the finite-dimensional case. Their copies commute with the interleaving symmetry. Direct sums instead express alternatives or classical control, and agree with the biproduct in the Hilbert category. These operations impose different constraints on overlap. Even for ordinary linear algebra, a family of maps on a common subspace does not automatically extend to a tensor-factor-preserving family of maps on a common multipartite carrier.

For free diagram categories, compositional equality is guaranteed by congruence closure: one may substitute equal parallel arrows in a typed context. In the CP extension, discarding factorizes over independent systems. In actual marked Hilbert models, gluing a copy structure over shared coordinate subspaces is more rigid, as the exact graph criterion in a later section shows. For arbitrary shared maps, a full isometry between corresponding copy bases requires both copy and delete equations, not merely equality of ranges. The appropriate context gluing groupoid can involve partial isometries with domains and ranges. Multiplying full-edge matrices around cycles tests full transport only when the domains are all the whole space.

The category of monoidal abstractions studied by Pavlović \cite[Ths.~3.4,4.3]{z95} identifies abstraction extensions with commutative comonoids under stated hypotheses; the induced Kleisli adjunction accounts for the extra operations available on chosen classical data. Dagger compatibility needs reality conditions. This clarifies how a copying context can be used in a programming language without imposing copyability on every quantum object. It does not replace a proof about actual common geometric realizations, because type-level extension and faithful physical model extension are distinct obligations.

\section{Quantum information: simplification and measurement-based circuits}
An application of graphical completeness is to validate circuit transformations. The graph-like ZX algorithm of Duncan et al. \cite[Th.~5.4 and Cor.~5.5]{z35} removes internal proper Clifford spiders by local complementation and suitable Pauli pairs by pivoting. The procedure tracks an explicit decreasing count and preserves focused gflow under the stipulated conditions. Its polynomial graph rewriting bound is not a proof of gate-count optimality for arbitrary circuits. Phase teleportation \cite[Alg.~4.5]{z47} symbolically tracks non-Clifford phase labels and their merges during simplification, then transfers the resulting phase changes to the original circuit. This can preserve connectivity while lowering T-count, but the optimal value is not determined by this procedure. The Pauli-gadget synthesis result \cite[Lem.~4.9 and Th.~4.10]{z79} uses Clifford conjugations to reduce overlap of two Pauli strings to at most one site, then commute or apply an Euler exchange. This gives explicit local reduction costs, not an optimum over all possible decompositions.

In measurement-based quantum computing, a graph state plus a labeled measurement pattern gives a computation with adaptive corrections. A flow condition ensures that suitable corrections can be performed in a compatible order. Backens et al. \cite[Th.~5.5]{z32} prove efficient ancilla-free extraction for measurement patterns with extended gflow and equal input/output counts. A frontier construction uses binary elimination and consumes vertices with a decreasing lexicographic measure. Simmons \cite[Ths.~4.5,4.7]{z98} gives polynomial flow recognition for labeled open graphs and extraction from Pauli-flow patterns by peeling off Pauli rotations and recovering the residual Clifford isometry. Mitosek \cite[Ths.~3.9,3.19]{z38} considers unknown measurement labels: the problem reduces to an existence problem over X/Z labels using the focused correction equations, and randomized finite-field tests yield the specified one-sided algorithm. This does not imply deterministic equality testing for arbitrary ZX diagrams.

Flow preservation under enlarging a graph also matters. McElvanney--Backens \cite[Props.~3.1--3.3,4.1,5.1]{z100} prove specified measurement-plane conversions, edge subdivisions and splitting rules preserve Pauli flow. Their vertex-splitting theorem assumes chosen planar/Pauli labels and tracks updates of correction sets. Generalized flow need not survive the same rewrite. The 2026 ZX-flow result \cite[Ths.~4.10--4.12,5.3]{z99} uses intrinsic semiweb decorations and identifies ZX-flow with Clifford-equivalence to graph-like Pauli-flow diagrams. Non-Clifford unfusion is subject to a restriction; this is a preprint with selected proof loci inspected. These structural criteria permit rigorous circuit extraction only for the hypotheses described. 

In contrast, de Beaudrap--Kissinger--van de Wetering \cite[Ths.~3.1,4.1,4.2]{z43} prove hardness of extracting circuits from arbitrary promised unitary-proportional ZX diagrams under explicit locality and precision assumptions. The reduction encodes a counting quantity in a one-qubit parameter and reads it from the extracted circuit at sufficient precision. This is a result about the promise problem and output precision, not hardness of constructing a circuit for every already specified finite matrix. The complexity contrast explains why identifying a structural class such as Pauli flow is useful and why its hypotheses cannot be discarded.

Graphical argumentation has also been applied to standard oracle-based algorithms. Carette--D'Anello--Perdrix \cite[Section~3.3]{z80} derive the sampling distribution for Simon's period-finding promise in SZX plus discard: use the oracle equations and diagram rewrites to show a uniform sample in the orthogonal complement of the period. The classical postprocessing is separate. Their Grover discussion expressly notes a gap in the desired fully formal implementation. We report this as an example of using diagrams to expose the intended algorithmic mechanism, not as a universal proof assistant or a proof of a resource advantage for a new family of algorithms.

\subsection{Compositional scalar evaluation and resource parameters}
A closed network of tensors of uniformly bounded local arity and uniformly bounded leg dimension can be contracted by dynamic programming on a tree decomposition with bounded incidence-graph treewidth. Without these bounds incidence treewidth alone is not a bound on the number or size of tensor indices that must be retained: a single vertex of arbitrarily large degree has incidence treewidth one but a dense local tensor has exponentially many entries in its degree. One may instead specify a bound on line-graph treewidth and leg dimensions or supply a bounded-arity expansion of high-degree generators and prove its semantic and width preservation. Explicit output of an open tensor can itself require exponential size even for disconnected wires; one should use a closed scalar contraction or a specified matrix entry when claiming an evaluation bound. The classical simulation theorem of Markov--Shi \cite[Ths.~4.5,4.6]{z77} relates contraction complexity to treewidth of the line graph, and under bounded local degree obtains the $\mathrm{poly}(T)\exp(O(w))$ cost for circuit graphs of treewidth $w$. This is an arithmetic evaluation statement with effective gates and specified product inputs and measurement outputs. It does not produce a bounded-length graphical derivation of equality. A state with a cut of Schmidt rank $r$ needs bond dimension at least $r$ on that cut; it may still permit different graphical presentations involving different vertex counts and phases.

Kuyanov--Kissinger \cite[Prop.~4.1 and Cors.~4.1--4.4]{z36}, a 2026 preprint, use binary cut rank to contract graph-like ZX diagrams by compressing across a rank decomposition, with a bound of order $4^R$ up to polynomial/logarithmic factors for a supplied width-$R$ decomposition. This is useful when the graphical structure has low rank-width despite large ordinary treewidth. It is not a proof of efficient optimal decomposition or of arbitrary exact arithmetic bit complexity.

Kissinger--van de Wetering \cite[Section~3]{z93} combine stabilizer decompositions of magic states with repeated graphical simplification and exact sum of scalar branch contributions. Since diagrams can simplify after each decomposition, residual non-Clifford spiders may cancel and reduce branching. Practical benefits do not determine minimum stabilizer rank or give a universal polynomial-time simulation. In a different direction Laakkonen--Meichanetzidis--van de Wetering \cite[Ths.~4,5]{z71} show evaluation of closed scalar ZH diagrams in each fixed dyadic-angle fragment is complete for the function class $\mathrm{FP}^{\#\mathrm P}$ in their counting-reduction sense: reduce the base fragment to a difference of two counts, then lower the angle level via a scalar splitting identity. A fixed level and exact scalar encoding are essential; this complexity theorem is not a proof of a general diagram equality lower bound. 

The affine Lagrangian relation presentation of Comfort--Kissinger \cite[Th.~4.16]{z46} further relates the projective odd-prime stabilizer setting to a category of affine Lagrangian subspaces. The assignment on states uses affine phase-space subspaces; extending along state--map duality and checking relational composition gives the monoidal equivalence. This captures the appropriate projective stabilizer semantics and supports a comparison of graphical and symplectic descriptions. It is not a scalar-sensitive replacement for the full quantum field.

\subsection{Code semantics and fault-sensitive equations}
A stabilizer encoder defines an isometry for a logical code and a stabilizer tableau. Khesin--Lu--Shor \cite[Ths.~II.4,III.2]{z48} represent Clifford encoders by canonical graph-like forms with row-reduced adjacency and local Clifford conditions. Row operations preserve the underlying tableau and allow an efficient normalization. An equivalence modulo local Clifford changes is weaker than literal equality of fully specified encoder maps, so one must not replace one classification by the other.

For logical surface-code operations, de Beaudrap--Horsman \cite[Section~6.1 and Appendix A.4]{z75} identify rough/smooth merges and splits with appropriate spider branches, including nontrivial classical measurement-dependent corrections. Their calculation of CNOT and T-injection at the logical level uses specified Kraus branches and ignores physically irrelevant phases where justified. Kupper et al. \cite[Ths.~3.1,4.1 and B.1]{z89} formalize defect-based logical computing by graphical equations and a doubled presentation equivalent to a restricted phase fragment. Their proof uses Lagrangian relations of logical operators in the surface-code assumptions. These are diagrammatic logical equivalences, not proofs of arbitrary microscopic fidelity.

Ordinary noiseless equivalence may not preserve behavior under faults. Rodatz--Poór--Kissinger \cite[Th.~3.11 and Prop.~3.12]{z94} introduce a weight-bounded fault comparison and show compositional behavior at the minimum common threshold, with a hardness reduction from minimum stabilizer-code distance. Rüsch--Rodatz--Kissinger \cite[Prop.~3.1 and Th.~6.2]{z90}, a subsequent preprint, claim a sound complete fault-gadget system for Clifford diagrams under the specified Pauli-fault models. The construction separates a normalized noiseless diagram from fault data with its own equivalence relation. A theorem for this enriched language cannot be transferred automatically to arbitrary noise channels or non-Clifford circuits. These studies illustrate how a changed equivalence necessitates a changed set of rules.

\subsection{Diagram arithmetic in differentiation}
Exact addition is not an ordinary operation of the raw ZX syntax even though every matrix sum has a diagram. Jeandel--Perdrix--Veshchezerova \cite[Ths.~4.8,5.6,5.10]{z84} construct controlled diagrams to represent sums of parallel maps and develop differentiation by tensor and composition product rules. The resulting derivative is a single diagram of the enlarged construction. Toumi--Yeung--de Felice \cite[Th.~3.9 and Cor.~4.3]{z59} instead formalize diagrammatic derivations and signed sums of processes, with a parameter-shift rule for appropriate generators. In a CP category negative coefficients are not physical operations; such a formal sum describes a calculation rather than a channel.

The algebraic ZX calculus admits different parameter conventions as well. Wang--Yeung--Koch \cite[Ths.~14,16]{z58} use differentiable coefficient functions and one-diagram addition to represent derivatives, with integration formulae limited to specified circuit-like situations. Shaikh--Wang--Yeung \cite[Th.~6.2 and Section 7.2.1]{z60} construct sums of Pauli operators as controlled ZXW diagrams, then express a finite-dimensional Hamiltonian exponential as a polynomial of degree below the matrix dimension via Cayley--Hamilton. For example if $H^2=I$, its exact exponential is $\cos t\,I-i\sin t\,H$; the general coefficients are more expensive to compute. Approximate Taylor/Trotter formulas are separate from exact equality. Neither differentiation nor finite matrix exponentiation supplies a generic efficient implementation of an arbitrary noncommuting Hamiltonian or a proof of avoidance of optimization degeneracies.

Finally, the normalization choice of de Beaudrap \cite[Lem.~4 and Lem.~E.5]{z50} explicitly tracks scalar factors in well-tempered ZX/ZH constructions. Symmetric conventions simplify some scalar calculations while requiring separate treatment of other rules, including certain zero or Euler cases. This example shows why practical diagram transformations must carry the exact semantics and scalar conventions through every operation, especially when amplitudes or probabilities are the outputs.
\section{Problem 1: exact gluing of coordinate copy structures}
Let $H$ have classical structure $\delta,\varepsilon$ as above.
\begin{proposition}[Copy-closed subspaces and intertwiners]
A linear subspace $K\subset H$ with $\delta(K)\subset K\otimes K$ is spanned by a subset of the copy basis. If $f:K\to L$ is an isometry between such subspaces intertwining copy and delete maps, it maps each chosen basis vector to a distinct chosen basis vector, with no arbitrary phase.
\end{proposition}
\begin{proof}
For $x=\sum_i x_i e_i\in K$, contract the first tensor factor of $\delta(x)$ against $e_i$. Since $\delta(x)\in K\otimes K$, the result $x_i e_i$ lies in $K$. All basis vectors occurring with nonzero coefficient belong to $K$ and span it. Conversely coordinate spans are copy-closed. For $e_i\in K$, $\delta_L f(e_i)=(f\otimes f)\delta_K(e_i)=f(e_i)\otimes f(e_i)$ and $\varepsilon_L f(e_i)=1$. The coordinate copyability calculation above shows $f(e_i)$ is a normalized basis vector of $L$. Isometricity makes those images distinct.
\end{proof}
On a one-dimensional ray, bases $e$ and $\lambda e$ for $\lambda\in U(1)$ have identical projection, but $\delta_{\lambda e}(e)=\lambda\,e\otimes e$ whereas $\delta_e(e)=e\otimes e$. If the same physical isometry identifies the ray, copy maps agree iff $\lambda=1$. This detects the loss of information in projection labels, not a genuinely cyclic obstruction.

Suppose a finite graph has one given special commutative dagger Frobenius algebra at each vertex, and shared coordinate subspaces with specified isometric identifications intertwining their induced copy and delete maps. Form a disjoint union of all basis labels and identify labels along edges by the corresponding partial bijections.
\begin{proposition}[Faithful copy-closed gluing]
A single finite-dimensional Hilbert space with one special commutative dagger Frobenius structure realizes all vertex structures isometrically, agreeing on the specified edge identifications and separating distinct basis-equivalence classes, if and only if no equivalence class contains two distinct labels from one vertex. If distinct classes must remain distinct copyable vectors, least possible dimension is their number.
\end{proposition}
\begin{proof}
Necessity follows from injectivity of each vertex isometry. For sufficiency assume the class condition. For a tree it holds automatically: a closed walk reduces by backtracking and an edge map followed by its inverse fixes the label. For an arbitrary graph the class condition is a finite equivalence-relation test. Let $C$ be the class set and take $H=\C^C$ with standard copy basis. Map each local basis label to its class vector. These maps are isometries, preserve $\delta,\varepsilon$ on the local spaces, and satisfy edge agreement. Distinct classes must be orthogonal by the one-structure classification, so the ambient dimension is at least $|C|$, attained here.
\end{proof}
Here the common realization is one global copy structure restricting to each vertex structure. The theorem excludes partial shared operations, multiple incompatible structures on one factor, or specified nonzero inner products between distinct copyable vectors. Such a nonzero shared Gram datum would be inconsistent. The original formulation Problem 1's copy-closed specialization is therefore solved by an elementary deduction; the broader question must explicitly specify partial operations or interacting Frobenius structures. This is not a claim that the initial wording necessarily guarantees copy-closedness.

\section{Marked qubit contexts: an exact classification}\label{sec:marked-qubit}
We report here an independently mathematically checked private companion manuscript \cite{frt20}, with prior-art scope explicitly separated. General finite-frame projective-unitary equivalence through cycle products is known from Chien--Waldron \cite{CW}; the Bloch expression for the triple scalar is also recorded in Magnot \cite{Magnot}. The following qubit specialization and exact wording of the equality distinction are useful in linking the lattice and diagram signatures; we do not make a priority claim.

A marked context is one orthonormal basis with each outcome ray labeled. A family is genuine when its unordered sets of outcome projections are pairwise different. Its projection data means the entire generated marked lattice, not a selected list of tests. Gauge equivalence permits one common complex-linear unitary carrying each marked ray to its counterpart and independent rephasings of individual vectors; it does not identify literal copy maps without those rephasings. Write $\operatorname{Tr}$ for the ordinary matrix trace. A closed scalar word of marked classical points uses the cyclic product
\[
 \mathcal B(v_1,\ldots,v_k)=\langle v_1,v_2\rangle\cdots\langle v_k,v_1\rangle
 =\operatorname{Tr}(P_1\cdots P_k).
\]
Each phase cancels exactly. The word is a genuine composition in the typed language: $v_i:I\to H$, with $I=\C$ in this concrete model, and $v_i^\dagger v_j:I\to I$.
Let
\[
 \sigma_x=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \sigma_y=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 \sigma_z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
The Pauli identity is
\[
 (u\cdot\sigma)(v\cdot\sigma)=(u\cdot v)I+i(u\times v)\cdot\sigma
 \quad (u,v\in\R^3),
\]
as follows by multiplying the nine pairs of Pauli matrices. Every Hermitian matrix of trace one is uniquely $(I+n\cdot\sigma)/2$ with real $n$; it is a rank-one projection exactly when $\|n\|=1$, by squaring and comparing. The two marks of context $j$ are therefore
\[
 P_j^{s}=\frac{I+s n_j\cdot\sigma}{2},\qquad s\in\{+1,-1\},\qquad n_j\in S^2 .
\]
Genuineness means $n_j\ne\pm n_k$ when $j\ne k$.

\begin{theorem}[All marked lattice diagrams]
For any genuine family of $m\geq1$ contexts in $\C^2$, the marked generated projection lattice is the horizontal sum of $m$ four-element Boolean algebras. Every two different rays meet at zero and join at the whole carrier; complementation exchanges the two marks in a context. Thus all genuine families of the same size have exactly the same marked lattice term relations.
\end{theorem}
\begin{proof}
Distinct one-dimensional complex subspaces of a two-dimensional space intersect in zero and span the whole space. A rank-one projection has a one-dimensional orthogonal complement, which is the other ray of its context. By genuineness all $2m$ rays are distinct. The set consisting of these rays, zero, and the whole carrier is closed under meet, join and complement; it is generated by the marks. The explicit bijection matching all marked rays preserves these three operations. Term evaluation and order are consequently preserved for arbitrary term length. In particular the $m=3$ case has exactly eight elements. In dimension one every complete rank-one context has the same sole ray, so there are no genuine triples. Dimension two is the smallest possible dimension of a genuine triple.
\end{proof}

\begin{theorem}[All gauge classes in minimal dimension]\label{thm:gram}
For $m$ marked genuine qubit contexts define $G=(g_{jk})$, $g_{jk}=n_j\cdot n_k$. The realizable matrices are precisely
\begin{equation}\label{eq:domain}
 G=G^T\succeq0,\qquad g_{jj}=1,\qquad
 \rank G\leq 3,\qquad |g_{jk}|<1\quad(j\ne k).
\end{equation}
For each such matrix the fibre of gauge classes consists of one class if $\rank G<3$, and two classes if $\rank G=3$. In the latter case choose any ordered independent triple of indices $i,j,k$; the two classes are distinguished by the sign of $\det[n_i,n_j,n_k]$.
\end{theorem}
\begin{proof}
Necessity of \eqref{eq:domain} is the ordinary real Gram-matrix identity. Conversely real spectral factorization produces $m$ columns in $\R^3$ with Gram matrix $G$ (adjoin zero rows if needed); the diagonal gives unit vectors and the strict bounds give distinct pairs of antipodes. The corresponding rank-one projections yield orthonormal bases, and therefore actual Frobenius structures.

Two lists with the same $G$ are related by an orthogonal map of their real spans: the rule $\sum_j c_j n_j\mapsto\sum_j c_j n'_j$ is well defined since the squared norms on both sides are $c^TGc$. It extends to an element of $O(3)$. If the span is proper then an orthogonal sign change on a complementary direction, fixing the target span, makes this extension orientation preserving. If the span is all of $\R^3$, the extension is unique, and its determinant is the ratio of the two oriented triple volumes. There are exactly two possibilities, both obtained by reflecting one of the lists.

Unitary conjugation of $n\cdot\sigma$ is a real orthogonal action on the three-dimensional traceless Hermitian space with inner product $\Tr(AB)/2$. The Pauli identity shows it preserves the cross product and hence orientation. Conversely any rotation around the unit axis $u$ through angle $\theta$ is implemented by the unitary
\[
 U=\cos(\theta/2)I-i\sin(\theta/2)u\cdot\sigma :
\]
expansion with the Pauli identity gives
\[
 U(n\cdot\sigma)U^\dagger=
 \big(n\cos\theta+(u\times n)\sin\theta+
 (1-\cos\theta)(u\cdot n)u\big)\cdot\sigma.
\]
Every element of $SO(3)$ is a rotation of this form, including the identity. For example an orthogonal orientation-preserving real matrix has an eigenvector of eigenvalue $1$ and restricts to a planar rotation on its orthogonal complement. Thus the physical common-unitary action is exactly $SO(3)$ on the axes. Matching rays then matches unit basis vectors up to their allowed phases. This proves both directions of the classification.
\end{proof}

For three contexts set $a=g_{12},\ b=g_{23},\ c=g_{31}$ and
\[
 \Delta=1+2abc-a^2-b^2-c^2.
\]
The complete parameter domain is
\begin{equation}\label{eq:triangle}
 |a|,|b|,|c|<1,\qquad \Delta\geq0.
\end{equation}
The strict two-by-two minor $1-a^2>0$ and its Schur complement show that the determinant condition is sufficient for positive semidefiniteness. More explicitly, let $h=\sqrt{1-a^2}$. A canonical realization is
\[
 n_1=(0,0,1),\qquad n_2=(h,0,a),\qquad
 n_3=\left(\frac{b-ac}{h},\frac{\omega}{h},c\right),
 \qquad \omega=\pm\sqrt\Delta .
\]
When $\Delta=0$ the two signs give one model. Direct substitution gives the three pair products, norm one, and $\det[n_1,n_2,n_3]=\omega$. The sign convention is fixed by this ordered triple, not by an arbitrary choice of spinor phases. The lattice-only fibre is the entire domain \eqref{eq:triangle} with this double-sheet structure: the marked OML alone cannot recover even a point of the base domain.

\section{Exactly how much extra data is necessary}
For all marked signs $s,t$,
\[
 \Tr(P_i^sP_j^t)=\frac{1+stg_{ij}}2.
\]
Hence the complete pairwise transition data is equivalent to $G$. For three marks,
\begin{equation}\label{eq:Bargmann}
 \Tr(P_i^sP_j^tP_k^u)=
 \frac{1+stg_{ij}+tu g_{jk}+us g_{ki}
      +i stu\det[n_i,n_j,n_k]}4 .
\end{equation}
Indeed expanding the three factors, the linear Pauli terms and the traceless cross-product terms have zero trace. The constant contributes $2/8$, the pair terms contribute $2g/8$, and the triple term contributes $2i\det/8$. This is the Bloch formula for the Bargmann invariant (see also Magnot \cite[Prop.~4.4]{Magnot}).

\begin{theorem}[Sharp reconstruction by one ordered triangle]\label{thm:bit}
For any finite genuine marked qubit family, its complete transition data and one choice of orientation sign for any independent triple, if such a triple exists, determine its gauge class, and hence every gauge-invariant, unitarily covariant diagram value in this language. No additional datum is needed if the Gram rank is at most two. If the rank is three, at least one binary distinction is necessary; one imaginary part of an ordered triangle scalar is sufficient.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:gram} gives the full fibres. For rank three, any independent ordered triple has nonzero determinant and \eqref{eq:Bargmann} determines its sign by the imaginary part. Conversely reflecting the axes leaves every transition unchanged and reverses this sign, so pairwise data cannot distinguish the two classes. Rank at most two has only one class without the extra bit. The identical gauge class implies identical values for all diagrams invariant under allowed rephasings and equivariant under common unitary transport: use the unitary on each $H$-wire and its tensor powers; internal transports cancel and unitary conjugation of a scalar is the identity.
\end{proof}
For nontrivial two-context families $G$ has rank two. No pairwise-probability-preserving orientation distinction is possible in dimension two with one or two contexts. An actual three-context example is supplied in the next section. Also a closed word with at most two marked projection factors has trace either $1$ or a transition probability (or $\Tr I=2$ for the empty word). It cannot detect the orientation; \eqref{eq:Bargmann} has length three and attains the lower bound. These are sharp minimum results for the stronger requirement of identical pairwise probabilities and for closed projection-word length, not a claim that every phase-sensitive two-context diagram is determined by qualitative lattice data.

\begin{corollary}[Sharp amplitude gap and real realizability]
At fixed transition data the possible ordered triple values are
\[
 \frac{1+a+b+c}{4}\ \pm\ \frac{i\sqrt\Delta}4.
\]
The modulus of their difference is $\sqrt\Delta/2\leq 1/2$. Equality holds exactly when the three Bloch axes are mutually orthogonal, equivalently when the three bases are pairwise mutually unbiased. A marked qubit family has a representative with all basis vectors real if and only if $\rank G\leq2$, equivalently all ordered triangle invariants are real.
\end{corollary}
\begin{proof}
The two values and their difference follow from \eqref{eq:Bargmann}. Hadamard's determinant inequality on the three unit columns gives $\sqrt\Delta\leq1$ with equality exactly for an orthonormal triple; alternatively volume equals the product of successive heights, each at most one. The transition formula identifies this condition with unbiasedness. Real rank-one projections have zero $y$ coordinate, so their Bloch vectors span a plane at most. Conversely if their span is at most two, rotate it into the $xz$-plane by an orientation-preserving orthogonal map. The resulting real symmetric rank-one projections have real unit eigenvectors; choose their real orthogonal complements. Finally all triple determinants vanish if and only if the span has dimension at most two.
\end{proof}
Here complementarity at the level of mutually unbiased bases is exactly $g_{ij}=0$; it is not detected by the marked lattice. No assertion is made that every phase-sensitive strong-complementarity equation is a projection invariant, or that three bases can all be strongly complementary. The standard categorical account of complementarity and phase groups is Coecke--Duncan \cite[Sects.~7--8]{z3}.

\section{The fixed composed equations}
We now give witnesses with the same marked syntax throughout. Let
\[
 z=\binom{1}{0},\quad x=\tfrac1{\sqrt2}\binom{1}{1},\quad
 y_\pm=\tfrac1{\sqrt2}\binom{1}{\pm i},\quad
 r=\frac1{\sqrt{10}}\binom{3}{1}.
\]
For each marked first outcome choose its orthogonal normalized second vector (e.g. for $y_\pm$ use $y_\mp$, for $r$ use $(-1,3)^T/\sqrt{10}$). Let $\mathcal M_0=(z,x,r)$, $\mathcal M_+=(z,x,y_+)$, $\mathcal M_-=(z,x,y_-)$. Each expression denotes three full marked bases, not just three isolated vectors. All have pairwise distinct antipodal Bloch pairs: $z$ is the $z$-axis, $x$ the $x$-axis, $r$ the axis $(3/5,0,4/5)$, and $y_\pm$ the $\pm y$-axis. Thus all their complete marked lattice diagrams are identical by the preceding marked-lattice theorem.

Let $D:I\to I$ be the fixed closed scalar diagram
\[
 D=(v_1^\dagger v_2)(v_2^\dagger v_3)(v_3^\dagger v_1),
\]
where the first mark of each context is used. Its adjoint has the same source and target. Direct scalar multiplication gives
\[
 \begin{array}{c|c|c|c}
 &D&D^\dagger&D=D^\dagger\\\midrule
 \mathcal M_0&3/5&3/5&\text{true}\\
 \mathcal M_+&(1+i)/4&(1-i)/4&\text{false}\\
 \mathcal M_-&(1-i)/4&(1+i)/4&\text{false}
 \end{array}
\]
Thus already the unphased copy/point/dagger language can have different amplitudes and different truth of a fixed equation with exactly the same entire marked projection-lattice data. In the whole domain \eqref{eq:triangle} this very equation is true precisely on the rank-two stratum $\Delta=0$. It classifies the equality gap, not just an isolated witness. The pair $\mathcal M_+,\mathcal M_-$ additionally agrees on all transition probabilities, including second outcomes, because $G=I_3$.

\begin{proposition}[The exact restriction for pure diagram equalities]\label{prop:mirror}
Suppose two marked qubit context families have equal transition data. Choose phase representatives using the gauge freedom. In a diagram language generated by the copy/delete structures, marked classical points, identities, swaps, dagger, composition, tensor products and fixed real scalars, there are corresponding phase representatives in which all exact diagram equalities agree between the two models; consequently any gauge-invariant such equality agrees. Nevertheless scalar values can differ by conjugation. If a fixed quarter-turn phase generator is adjoined, identical transition data can coexist with a different truth value of a gauge-invariant fixed equation.
\end{proposition}
\begin{proof}
In rank at most two the families are gauge-equivalent. In rank three the second class is represented by entrywise conjugation of the first in the standard basis: conjugation acts on Bloch triples by $\operatorname{diag}(1,-1,1)$, a reflection. By the classification, any other representatives of its class are obtained from these conjugate structures by one common unitary and individual rephasings. On conjugate representatives all generating vectors and basis copy/delete matrices are conjugate entry by entry: indeed $\delta=\sum_a (e_a\otimes e_a)e_a^\dagger$, $\varepsilon=\sum_a e_a^\dagger$. Real constants, identities and swaps are unchanged. Entrywise conjugation commutes with matrix multiplication, tensor product, real scalar multiplication and adjoint. Induction on every diagram gives its conjugated matrix. An equality of two matrices holds if and only if their conjugates are equal. Removing allowed rephasings can only be used for equations invariant under that gauge. This argument does not claim that literal ungauged copy maps on rephased bases coincide. The table above gives different complex scalar values at the same transition data.

For the extended language adjoin the fixed first-context $\pi/2$ phase gate
\[
 S=P_1^+ +i P_1^-:H\longrightarrow H .
\]
It is the usual diagonal phase gate relative to the marked first basis; the label $\pi/2$ is held fixed under comparison and not conjugated. Set $J=v_{1,-}^\dagger S v_{1,-}:I\to I$, identically $i$, independent of basis phase. The single fixed equation of scalar diagrams
\[
 D=J D^\dagger
\]
is true in $\mathcal M_+$ and false in $\mathcal M_-$, as is checked by multiplying $i(1-i)/4=(1+i)/4$ and $i(1+i)/4=(-1+i)/4\ne(1-i)/4$. It uses the same type, marks and numerical phase label on both sides in both models. Since all point phases cancel, it is genuine closed-loop information, not a comparison of differently phased basis vectors. The extra fixed nonreal phase is essential to this stronger equal-transition equality separator.
\end{proof}

More generally, on a fixed rank-three transition fibre the equation $D=J D^\dagger$ is true for at most one orientation whenever it is true at all: if both $z$ and $\bar z$ satisfy $z=i\bar z$, then $z=0$, which is impossible for an independent triangle. One need not tune the phase label to distinguish the amplitudes; any nonzero oriented triangle itself distinguishes them. The displayed quarter-turn example uses the maximal-gap triple, and a single fixed phase value suffices there.

\begin{remark}[Why marks matter]
If all outcome relabellings are permitted, a simultaneous reversal $n_j\mapsto-n_j$ of every outcome label changes orientation and fixes the Gram matrix. Hence the two marked orientation classes merge in the unmarked setting. If context permutations and independent outcome swaps are also allowed, the unmarked quotient is exactly the Gram domain under $G\mapsto D P^T G P D$, where $P$ is a permutation matrix and $D$ a diagonal sign matrix. Indeed these are precisely the relabelling actions, all arise physically as relabellings, and a global sign reversal accounts for the remaining orientation ambiguity. Conversely any ray-equivalence after such relabelling preserves the transformed Gram matrix. The original question keeps specified projection symbols so a fixed labelled loop is meaningful; relabelling it differently in the two models would change the tested diagram.
\end{remark}

\section{Problem 2: phases, holonomy and genuine cycle obstructions}
For a connected graph of full Hilbert-space identifications $t_{uv}:H_u\to H_v$ with $t_{vu}=t_{uv}^{-1}$, existence of isometries into one space satisfying $h_vt_{uv}=h_u$ is equivalent to identity of the transport product around each fundamental cycle. Choose $h_{root}$ and extend along a spanning tree; each missing edge agrees iff its loop product acts trivially. Gauge changes conjugate loop products and cannot remove a nonidentity invariant. In phase-only $U(1)$ systems the loop product is scalar and invariant, while in projective rather than exact diagrams the scalar may be irrelevant.

If every edge map is a full copy-basis isomorphism, the relevant group is permutations, not arbitrary phases. A triangle on two basis vectors with identity on two edges and swap on the third is locally compatible; every edge map intertwines the Frobenius structure; yet literal global identification is impossible because holonomy swaps the labels. The dimension-one permutation case has no nontrivial swap. This is minimal in that restricted full-basis simple-cycle setting, but Problem 2 asks about local complementarity and global phase compatibility, which do not necessarily reduce to permutations. The triangle should not be called the complementary-structure solution.

For partially overlapping frames, record the groupoid of isometries between subspaces with domain and range. Path products may be partial isometries and cycle equality must be checked on the common transported domain. Treating each edge as a full unitary loses this information. The interaction of local Fourier/phase constraints with such partial domains and relative gauge stabilizers is the hard issue. For rank-one rays, the phase invariant $B_{ijk}$ detects a gauge-independent distinction, but cannot alone give a full family of coherent complementary observables. If all pair overlaps of a ray family are nonzero, choose a root vector and rephase its overlaps positive; the complex triple products involving the root determine every remaining Gram entry. The Gram matrix determines unitary equivalence on the span. If zeros occur, choose a spanning forest of the nonzero-overlap graph and use its fundamental cycle products along with all magnitudes, as established in the general frame theorem \cite{CW}. Ordinary rank-one phase transport is thus an elementary baseline for stronger complementarity-cycle classification.

\section{Problem 3: exact finite-word dimension versus tensor-diagram dimensions}
A prescribed finite list of vectors $\{\xi_j\}$ with Gram matrix $G=(\langle\xi_i,\xi_j\rangle)$ requires Hilbert dimension at least $\operatorname{rank}G$: writing the vectors as columns of a matrix $T$, $G=T^*T$. A PSD factorization gives a realization in exactly that dimension. The difficulty is that vectors arise from specified maps, not independent symbols.

A restricted constructive theorem handles finite trajectories in one carrier. Start from a given realization involving preparations, unitary operators, PVMs and reflections $I-2P$ of outcomes. Track all intermediate vectors in a prescribed finite list of words. For every PVM on a tracked input, include all outcome vectors in the list (even unused ones), but do not recursively include arbitrary new words. Let $W$ be their span. For a fixed PVM, spans of corresponding images for different outcomes are orthogonal, and each tracked input is their sum. On $W$ assign projections onto these spans, distributing any remaining orthogonal complement to one outcome. The assigned PVM and reflections act exactly as original on all tracked inputs. For each named unitary, the tracked input and output Gram matrices coincide, so their prescribed partial linear map is well-defined and isometric. Extend it to a unitary of $W$ by identifying equal-dimensional orthogonal complements. Repeating separately for every named operation preserves all trajectories and Gram inner products in dimension exactly the rank of the saturated list. Extra required PVM outcomes may increase this rank beyond that of the originally specified Gram data.

This does not preserve arbitrary operator equations on untracked vectors, tensor-factor labels, relations between named unitaries, or infinitely many diagrams. In a tensor network the Schmidt rank of a bipartite tensor relative to a cut is a lower bound on bond dimension across that cut. For a single tensor and fixed tree, successive Schmidt decompositions can realize a tree tensor network with local bond ranks. But when many diagrams share a specified operation, independent factorizations may alter that operation. The residual is simultaneous factorization respecting shared labels, not mere tensor rank.

\section{Author's research connections}
P8 v0.9 \cite{hig8} contains the relevant results in Sections 17--19. Theorem 17.1 gives a compatibility criterion over finite-dimensional generated boundary algebras for two fixed operator representations. Corollary 17.2 computes finite ampliation minimum from proportional multiplicity vectors. Theorem 18.1 detects forced orders through least envelopes in original edge biduals; Theorem 19.1 characterizes full simple-cycle compatibility by exact intersection of endpoint unitary transports along both arcs. In diagram semantics a shared map may be a morphism between tensor powers rather than a projection; it must intertwine copy/delete and phase generators. The coordinate copy tree argument is a restricted analogue, not a result deduced just by renaming the unitary transports.

P9 v0.17 \cite{hig9} distinguishes weak generation by orthosums and complements from arbitrary lattice generation. Its additive-corank theorem (Theorem 32.1) gives finiteness when rational additive rank exceeds real span dimension by at most two. Theorem 33.1 assumes a nonempty fixed-profile class of finite-dimensional models, closed under finite direct sums, all of whose weak closures are finite. Sections 33.2--33.3 give unconditional uniform finite-cardinality bounds for the PVM profiles $(m,n,3)$ and $(m,n,2,2)$; they yield existence of a uniform bound on minimum realizing finite dimension among finitely many marked weak table types, but not a numerical effective bound. Arbitrary ternary order determination remains open. Such finite sets can specify a finite collection of preparation or reflection labels for a categorical model but do not determine amplitudes, tensor decomposition or phased diagram equality. The finite trajectory argument above is self-contained; no completeness result for arbitrary process programming is inferred from the author's earlier measurements-and-reflections paper.

\section{Open questions and research directions}
\subsection{Problem 1}
\textbf{Importance: high for categorical context gluing; status: copy-only graph criterion proved.} Define shared subspaces and specify whether copy maps carry them into their own tensor squares. If yes and one global structure is intended, the proposition gives a necessary and sufficient condition, including cycles, and minimum dimension with distinct-label conditions. The residual is partial shared copy data or gluing several incompatible SCFAs on the same factor. First classify a two-vertex shared ray with fixed common projection and local copy maps restricted into some shared part. Use explicit equations for restrictions and Gram compatibility of remaining images. Then formulate a tree induction preserving all preceding morphism values, not just projections. This yields a compositional extension theorem in a stipulated category, not general OMP projection embeddability.
\subsection{Problem 2 and the phase-reconstruction question}
\textbf{Importance: high for phase-sensitive context classification.} Full-basis permutation holonomy and rank-one cycle invariants are elementary established baselines. The exact qubit orientation classification above settles the minimum-dimensional genuine marked-context problem under ray gauge; the residual is higher-dimensional interacting structures not determined by that classification. Formulate a finite family of locally strongly complementary pairs with shared partial decompositions and exact scalar conventions. Use the relative phase group stabilizing each pair, compute edge transports in this group, and test a simple cycle where local groups are nontrivial but choices cannot satisfy common closure. If no obstruction is possible prove coherent extension around the cycle. A counterexample requires all local diagrams and edge tests to hold and global unsatisfiability for the same shared data. Mismatched phases on a single ray are not enough. Determine minimum dimension and cycle length independently of global ZX completeness.
\subsection{Problem 3}
\textbf{Importance: high for shared process dimension.} Finite-trajectory compression settles a vector-word class with no global operator-relations requirements. Next fix a tree network with specified input/output types and local gates, complete Gram data of intermediate states including shared operation usages. Seek a rank bound respecting tensor factors and simultaneous reuse. A necessary lower bound is maximum Schmidt rank across a cut (or local-type dimension if larger), but equality for one tensor does not imply the joint result. Prove simultaneous Gram-kernel consistency on each boundary support, then extend isometries preserving shared values. Take a two-branch test with reused reflection and common ancilla. A solution gives ancilla-minimum classification for a stated language, not general circuit minimization.
\subsection{Problem 4}
\textbf{Importance: medium-high for effective equation theory.} Fix a finite scalar-sensitive Clifford+$T$ generator alphabet and the specified sound complete rewrite calculus, typing every generator and every derivation step and counting wire widths and explicit scalar coefficients. Define diagram width as treewidth of its undirected incidence graph (including boundary vertices) for a fixed bounded-arity alphabet with bounded wire dimensions. If high-arity spiders are permitted as primitives, use a specified bounded-arity expansion with its width tracked or control the local tensor sizes and line-graph width explicitly. For semantically equal bounded-treewidth diagrams, classify whether a normal-form derivation has length polynomial in input size and exponential only in width. Bounded-width tensor contraction is arithmetic matrix evaluation, not necessarily short derivation in the graphical rules. First translate one contraction into a controlled rewrite derivation with scalar coefficient complexity, then compose without width blowup. A lower bound needs an invariant valid against alternative rules. Mere existence of a computable proof-length bound in a finite complete syntax is already a logical consequence.

\section{Conclusion} Copy-closed and word-state propositions are elementary deductions stated with explicit hypotheses, not priority claims. Hard questions concern genuinely shared partial structures, phase holonomy with interacting observables, and compositional complexity. Known global ZX completeness is not reopened.

\end{document}